\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=28mm]{geometry}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage{amsmath,amssymb}
\usepackage{fancyhdr}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={A Proof of Wiegold's Logarithmic Conjecture for BFC Groups},
  pdfauthor={Aran S. Ziegler},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{A Proof of Wiegold's Logarithmic Conjecture for BFC Groups}
\author{Aran S. Ziegler}
\date{1 January 2027}

\ifPDFTeX
  \DeclareUnicodeCharacter{00B2}{\ensuremath{{}^{2}}}
  \DeclareUnicodeCharacter{00B7}{\ensuremath{\cdot}}
  \DeclareUnicodeCharacter{00B9}{\ensuremath{{}^{1}}}
  \DeclareUnicodeCharacter{00D7}{\ensuremath{\times}}
  \DeclareUnicodeCharacter{0393}{\ensuremath{\Gamma}}
  \DeclareUnicodeCharacter{0394}{\ensuremath{\Delta}}
  \DeclareUnicodeCharacter{039B}{\ensuremath{\Lambda}}
  \DeclareUnicodeCharacter{03A0}{\ensuremath{\Pi}}
  \DeclareUnicodeCharacter{03A3}{\ensuremath{\Sigma}}
  \DeclareUnicodeCharacter{03B1}{\ensuremath{\alpha}}
  \DeclareUnicodeCharacter{03B2}{\ensuremath{\beta}}
  \DeclareUnicodeCharacter{03BA}{\ensuremath{\kappa}}
  \DeclareUnicodeCharacter{03BB}{\ensuremath{\lambda}}
  \DeclareUnicodeCharacter{03C3}{\ensuremath{\sigma}}
  \DeclareUnicodeCharacter{2032}{\ensuremath{\prime}}
  \DeclareUnicodeCharacter{2074}{\ensuremath{{}^{4}}}
  \DeclareUnicodeCharacter{2075}{\ensuremath{{}^{5}}}
  \DeclareUnicodeCharacter{207B}{\ensuremath{{}^{-}}}
  \DeclareUnicodeCharacter{2080}{\ensuremath{{}_{0}}}
  \DeclareUnicodeCharacter{2081}{\ensuremath{{}_{1}}}
  \DeclareUnicodeCharacter{2082}{\ensuremath{{}_{2}}}
  \DeclareUnicodeCharacter{2083}{\ensuremath{{}_{3}}}
  \DeclareUnicodeCharacter{2086}{\ensuremath{{}_{6}}}
  \DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
  \DeclareUnicodeCharacter{21A6}{\ensuremath{\mapsto}}
  \DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
  \DeclareUnicodeCharacter{220F}{\ensuremath{\prod}}
  \DeclareUnicodeCharacter{2212}{\ensuremath{-}}
  \DeclareUnicodeCharacter{221E}{\ensuremath{\infty}}
  \DeclareUnicodeCharacter{2227}{\ensuremath{\wedge}}
  \DeclareUnicodeCharacter{2229}{\ensuremath{\cap}}
  \DeclareUnicodeCharacter{222A}{\ensuremath{\cup}}
  \DeclareUnicodeCharacter{2260}{\ensuremath{\ne}}
  \DeclareUnicodeCharacter{2264}{\ensuremath{\leq}}
  \DeclareUnicodeCharacter{2265}{\ensuremath{\geq}}
  \DeclareUnicodeCharacter{2286}{\ensuremath{\subseteq}}
  \DeclareUnicodeCharacter{2295}{\ensuremath{\oplus}}
  \DeclareUnicodeCharacter{230A}{\ensuremath{\lfloor}}
  \DeclareUnicodeCharacter{230B}{\ensuremath{\rfloor}}
  \DeclareUnicodeCharacter{25C3}{\ensuremath{\triangleleft}}
\fi
\begin{document}
\maketitle
\begin{abstract}
We prove the logarithmic form of Wiegold's conjecture for BFC groups. If
every conjugacy class of a group \(G\) has at most \(n\) elements, then
its derived subgroup is finite and has order at most
\(n^{(1+\log_2 n)/2}\). This improves the general bound of Guralnick and
Maróti to the conjectured bound, which is attained at powers of two. The
proof uses a common chief series to bound the contributions from central
layers, alternating pairings and first cohomology; it separately matches
the prime parts of perfect central covers and combines two estimates for
the same maximal conjugacy-class size. Two established consequences of
the classification of finite simple groups are used. A Lean 4
formalisation proves the full group-theoretic implication from precisely
these two published results and supplies a proof of Burnside's two-prime
theorem.
\end{abstract}



\section{Statement and conventions}\label{statement-and-conventions}

Let B(G) be the supremum of the cardinalities of the conjugacy classes
of a group G. Put f(x)=x(x+1)/2 and use logarithms to base two unless a
different base is indicated. Write G′ for the subgroup generated by the
commutators.

\textbf{Theorem (logarithmic form).} For any group G with
B(G)≤n\textless∞, the derived subgroup G′ is finite and

\[
|G'|\le n^{(1+\log n)/2}.
\]

The target is the logarithmic form of Wiegold's BFC conjecture,
explicitly stated by
\href{https://doi.org/10.1017/S1446788700005905}{Bride (1970), p.~9} and
in
\href{https://www.renyi.hu/~maroti/avgdimrevextra.pdf\#page=4}{Guralnick--Maróti
(2011), p.~4 of the author's version}. Guralnick--Maróti's Theorem 1.9
gives the previous general estimate with 7 in place of 1;
\href{https://arxiv.org/html/2609.31387v1}{Gorshkov, arXiv:2609.31387v1,
introduction (25 September 2026)} identifies that bound as the best
known at that date. Wiegold's own
\href{https://doi.org/10.1017/S1446788700007758}{1969 account, (1.1)}
describes an earlier, stronger arithmetic version using the number of
prime divisors of the exact maximum with multiplicities. We make no
claim for that version.

We first work with finite groups. Write X=log B(G). The aim is log
\textbar G′\textbar≤f(X). A chief factor U of G means A/B with
B\textless A normal in G and no G-normal subgroup strictly in between,
with its G-action by conjugation. Such a factor is elementary abelian,
regarded as an irreducible module over its prime field, or a product of
isomorphic nonabelian simple groups. Use every occurrence in a chief
series with its multiplicity. The multiset with G-action is independent
of the series by refinement with operators.

For a module V write d\_V(x)=dim V−dim Fix\_V(x). For any group H acting
on V write A\_H(V) for the dimension of the invariant alternating
bilinear forms. In characteristic two alternating still means vanishing
on the diagonal. The cross term in A\_H(V⊕W) beyond A\_H(V)+A\_H(W) is
dim Hom\_H(W,V*), by the arbitrary pairing across the summands. For an
irreducible V let h\_H(V)=dim H¹(H/C\_H(V),V*), where C\_H(V) denotes
the kernel of the action. Put c\_p=log p for a prime p.

The proof has two estimates on X. The first uses an average over a
single coset to account for the quotient and the normal layers
simultaneously. The second takes a possibly different class entirely
inside the nilpotent residual and counts at least two residual classes
within it. The latter estimate handles all the binary linear characters
together.

The following two specialist estimates suffice. We also use standard
finite-group and module theory (including Burnside's two-prime theorem),
and give the breadth argument of Skutin in §8. The Lean development
supplies its own proof of Burnside's theorem using the standard
character argument; only A2 and A4r remain explicit theorem hypotheses,
both classical consequences of the classification of finite simple
groups. A cover of T below means a finite perfect group P mapping onto T
with central kernel. That kernel is precisely Z(P) since T has trivial
centre.

\begin{itemize}
\tightlist
\item
  A2. For every nonabelian finite simple T the number κ(T) of its
  conjugacy classes is at most \textbar T\textbar\^{}(41/100). This
  follows directly from
  \href{https://dornsife.usc.edu/jason-fulman/wp-content/uploads/sites/224/2023/06/bounded.pdf\#page=30}{Fulman--Guralnick,
  Proposition 5.3, printed p.~3052}, applying the finite almost simple
  group estimate to T via its inner automorphisms. Equivalently
  \(\kappa(T)^{100}\le |T|^{41}\). The mean centralizer order is κ(T),
  by summing over conjugacy classes. The exponent also appears in
  \href{https://www.renyi.hu/~maroti/avgdimrevextra.pdf\#page=3}{Guralnick--Maróti,
  revised Theorem 1.5}.
\item
  A4r. The centre of a finite quasisimple group can be generated by at
  most two elements. See
  \href{https://annals.math.princeton.edu/wp-content/uploads/annals-v165-n1-p05.pdf\#page=10}{Nikolov--Segal,
  \emph{On finitely generated profinite groups I}, Ann. Math. 165
  (2007), p.~180, proof of Corollary 2.3}. They state the classification
  consequence for the quasisimple case, citing {[}G, Table 4.1{]} and
  {[}GLS, §6.1{]}. One may take the word w=x if concerned about the word
  restriction in the corollary; then no nontrivial simple group
  satisfies the law. \textbf{No} rank assertion for arbitrary central
  products is being used.
\end{itemize}

\section{Counting central layers by
pairings}\label{counting-central-layers-by-pairings}

Let O\^{}p(H) be the subgroup generated by the elements of order prime
to p, equivalently the least normal subgroup with p-group quotient.
Suppose H=O\^{}p(H). Let V be the direct sum over F\_p of all the
noncentral elementary abelian p-chief factors U of H. Write
\textbar H\textbar\_p for the p-part of \textbar H\textbar. For each
nonabelian simple isomorphism type T write r\_T(H) for its multiplicity
among the composition factors of H.

\textbf{Claim.} There exist covers P\_\{T,i\}→T, one for each
1≤i≤r\_T(H), such that

\[
\log_p|H|_p\le\dim V+A_H(V)+\sum_Uh_H(U)+\sum_T\sum_i\log_p|P_{T,i}|_p.\tag{1}
\]

The sum over U uses the summands of V, with repetitions. The covers are
witnesses produced in this induction, not prescribed data on a chosen
series. Only their simple quotients and multiplicities must match. They
can be taken to be sections of H.

We induct on \textbar H\textbar. Every quotient satisfies the same
generation assumption. If H is abelian there is no p-part. Otherwise
choose N minimal among normal subgroups not contained in Z(H), and put
Z=N∩Z(H). Then U=N/Z is a chief factor. Take a series through Z,N.

If U is a product of nonabelian simple groups, N′ maps onto U and
minimality gives N′=N. For each direct factor of U let L\_i be its
inverse image in N and set P\_i=L\_i′. Since the image of L\_i is
perfect, L\_i=P\_i Z. As Z is central this gives P\_i=P\_i′, and P\_i is
a cover of the corresponding simple factor. For i≠j the commutators of
L\_i and L\_j lie in Z. For fixed y∈L\_j the map x↦{[}x,y{]} on L\_i is
then a homomorphism into Z, giving {[}P\_i,L\_j{]}=1. Thus
multiplication maps the direct product of the P\_i onto their product
S≤N. We have N=SZ so N=N′=S′≤S. In particular \textbar N\textbar\_p
divides ∏\_i \textbar P\_i\textbar\_p even if the centres overlap. These
are exactly the nonabelian composition occurrences inside N; all the
other factors of N lie in the central kernel. Apply induction to H/N and
concatenate the lists. There are no new noncentral p-modules in N. This
proves (1) in this case.

Otherwise U is elementary abelian of characteristic q. Then N has class
at most two and its Sylow q-subgroup is characteristic and maps onto U.
Minimality makes N a q-group. For q≠p apply induction directly. For q=p,
the action on U cannot be trivial. Otherwise for each x∈N the commutator
with x defines a homomorphism H→Z, necessarily trivial. Consequently
{[}N,H{]} maps onto U, hence {[}N,H{]}=N.

Commutation induces a surjection from the exterior square of U onto N′,
since commutators are central in N, independent of lifts modulo Z and
have exponent dividing p.~Dualizing gives log\_p
\textbar N′\textbar≤A\_H(U). For D=N/N′ written additively, {[}D,H{]}=D
and pD is fixed by H, so pD={[}pD,H{]}=0. The module D for L=H/N maps
onto U with kernel Z/N′ on which L acts trivially. Since D* has no
invariant vector, there is an injection

\[
(Z/N')^*\longrightarrow H^1(L,U^*).
\]

Indeed lift a functional to D* and take its differences under L. These
differences are a cocycle valued in U*. If it is a coboundary there is
an invariant lift, necessarily zero.

Let J be the kernel of L acting on U. Restriction to J is an
L-equivariant homomorphism J→U* for each cocycle. Coboundaries restrict
to zero, and cocycles vanishing on J factor through L/J. Hence

\[
\log_p|Z/N'|\le h_H(U)+\dim\operatorname{Hom}_L(J/[J,J]J^p,U^*).
\]

The elementary abelian source has a composition series with L-action
given by a portion of a chief series of L. By left exactness the Hom
dimension is bounded by the sum on these factors. Trivial factors give
zero, so with V₀ the sum of noncentral p-chief factors of L this is at
most dim Hom\_H(V₀,U*). All actions above N inflate with the same image
as before. Therefore the increments in (1) for V=U⊕V₀ pay exactly the
required types of contributions, counting each cross pairing only once.
This proves (1).

\section{A common quotient for all the
primes}\label{a-common-quotient-for-all-the-primes}

Let R be the stable term of the lower central series of G. Thus Q=G/R is
its largest nilpotent quotient, R≤G′ and {[}R,G{]}=R. Choose one G-chief
series through R. For each prime p dividing \textbar G\textbar{} put
K\_p=O\^{}p(G). Then

\[
R\le K_p,\quad K_p/R=Q_{p'},\quad K_p=O^p(K_p),\quad |K_p|_p=|R|_p,
\]

where Q\_\{p′\} is the product of all Sylow subgroups of Q except
Q\_p.~These facts follow from the description by generators and the
nilpotence of Q.

Consider a noncentral elementary abelian p-factor U of G inside R. Its
restriction to K\_p is semisimple, since the sum of its simple
K\_p-submodules is nonzero and G-invariant. Its isotypic components are
permuted transitively by G. No summand is trivial, since otherwise the
space of fixed vectors of K\_p is nonzero and G-invariant, and U would
factor through a p-group in characteristic p and be trivial. A central
G-factor stays trivial on restriction. A nonabelian chief factor refines
under K\_p into products of nonabelian simple groups because its full
group of inner automorphisms is present. Thus refining the chosen series
inside R under K\_p yields the precise p-module list needed for (1) on
K\_p.~There are no further p-factors or nonabelian factors above R in
K\_p.

Group the noncentral p-factors U into those on which R acts trivially
and those on which R acts nontrivially. Call the former outer and the
latter inner in this proof. Inner factors have no trivial
R-constituents, by the same semisimplicity argument. Thus the two groups
of factors have no cross pairings over K\_p.~Write U\_p for the sum of
the outer factors, viewed as Q-modules. Their images on restriction to
K\_p have order prime to p and h vanishes by averaging cocycles.

Apply (1) to K\_p for each p in the set Π of prime divisors of
\textbar G\textbar. The module list, with its action, may be read off
the refinement above since the chief factors with operators do not
depend on the series. The covers produced by the induction need not
arise from that refinement. The quotient G/K\_p is a p-group, so the
number of covers of each type T is exactly r\_T=r\_T(G) for every p, by
composition multiplicities. Write these covers as P\_\{p,T,i\} in any
order for each (p,T).

Using \textbar G′\textbar=\textbar Q′\textbar·\textbar R\textbar{} and
multiplying column p by c\_p converts (1) into the base-two bound

\[
\begin{aligned}\log|G'|&\le\log|Q'|+C_{\rm out}+C_{\rm in}+C_s,\\ C_{\rm out}&=\sum_p c_p(\dim U_p+A_{Q_{p'}}(U_p)),\\ C_s&=\sum_{p\in\Pi}\sum_T\sum_{i=1}^{r_T}\log|P_{p,T,i}|_p.\end{aligned}\tag{2}
\]

Here C\_in is the sum at each p of c\_p times the dimension, invariant
alternating dimension and summed h of the inner modules, computed over
K\_p on the restricted sum with h taken on individual simple summands.
The last line sums logarithms of \textbf{p-parts} only. We will combine
these entries across primes in §6 before applying any bound for a whole
cover.

\section{The cost of the inner
factors}\label{the-cost-of-the-inner-factors}

Fix p, put K=K\_p and consider the simple K-summands in the inner part
of §3. Separate those having nonabelian image from those having abelian
image. There is no cross pairing, by irreducibility. For each collection
its weight will be half its F\_p-dimension multiplied by c\_p.

\textbf{Nonabelian image.} Group equal and dual simple types together.
For a group of j copies in total put d=dim U and e=dim End\_K(U) for one
such simple type. The endomorphism ring is a finite field, so d/e≥2
since otherwise the image would be abelian. The alternating dimension is
at most e j(j+1)/2 by Schur's lemma on each diagonal and unordered pair.
We have c\_p d²/e≥6. Indeed for odd p use d≥2 and log 3\textgreater3/2.
For p=2, dimension two with nonabelian image would give a quotient
GL₂(2)\(\cong\)S₃ of K and thus a quotient of order two, impossible.
Dimension at least three suffices.

\textbf{Generation.} The prime-order generator idea is suggested by
\href{https://mathoverflow.net/questions/387146/cfsg-free-bound-for-the-number-of-generators-of-a-finite-simple-group}{G.
Robinson}; we choose each new element outside the normalizer. For each
nonabelian simple T choose q≥5 a prime dividing \textbar T\textbar.
Start with a single element of order q; whenever the subgroup H
generated to date is proper, adjoin an element of order q outside
N\_T(H). Such an element exists since the q-order elements generate T
and H is nontrivial proper. Writing J for the enlarged subgroup,
{[}J:H{]}≥q+1. Indeed the action on the cosets of H is nontrivial, hence
the degree is at least q since J is generated by elements of order q. At
degree q, H would act trivially because it is itself generated by
order-q elements and fixes a point. Then H would be the kernel and
normal in J, excluded.

After two generators the order is at least 55. For q≥7 this follows from
q(q+1)≥56. For q=5, any order below 55 not excluded yet is 30,35,40,45
or 50. At 50 the Sylow 5-subgroup is normal and contains both
generators, impossible. For the other orders Sylow 5-count is
\textgreater1 (otherwise both elements lie in a common cyclic group of
order five) and hence must be 6 at order 30. The resulting 24 elements
of order five force a normal Sylow 3-subgroup by counting. Modulo it the
order-ten quotient has normal Sylow 5-subgroup, so its inverse image of
order 15 contains both generators, impossible.

Thus if the final number of generators is k\_T, then k\_T≥2 and

\[
|T|\ge55\cdot6^{k_T-2}.
\]

For k\_T≥3 we shall use the slightly stronger bound
\textbar T\textbar≥360·6\^{}(k\_T−3). Indeed if the final index is at
least seven, the lower bound becomes 385·6\^{}(k\_T−3). If it equals six
the faithful coset action embeds T in A₆ by perfectness. Its order
divides 360 and is at least 330·6\^{}(k\_T−3), forcing k\_T=3 and
\textbar T\textbar=360. In particular

\[
y=\log|T|\ge42/5+(5/2)(k_T-3)\quad\text{for }k_T\ge3,
\]

as 360⁵\textgreater2⁴² and 6²\textgreater2⁵.

\textbf{Cocycles.} Set k=max\_T k\_T over the nonabelian composition
factors of G, or 1 for solvable G. For each simple K-module U in §4
having nonabelian image put D=K/C\_K(U), V=U*, d=dim V. Then

\[
h_K(U)\le(k-1)d.
\]

Indeed V is faithful and simple for D. If N◃D is minimal normal then
V\^{}N=0. For any normal subgroup with zero fixed space, restriction on
first cohomology is injective: subtract a coboundary so the cocycle
vanishes on that subgroup, then compare z(ng) and z(g·g⁻¹ng) to see
every value z(g) is fixed by N. If N is abelian, it must be elementary
abelian of order prime to the characteristic (a normal p-subgroup would
have a nonzero invariant subspace and hence act trivially), and
averaging kills H¹(N,V). Otherwise N=T\^{}a; this T occurs among the
composition factors of G since K◃G and D is its quotient. Restriction
V\textbar\_N is semisimple by the socle argument and has no trivial
constituents. On each simple summand W choose one direct factor T\_i
acting nontrivially. Its fixed space is zero by normality in N, so
restriction injects H¹(N,W) into H¹(T\_i,W). Cocycles there are
determined by values on k\_T generators, and coboundaries have dimension
dim W. Thus h≤(k\_T−1)dim W on this summand. Add over W. This works over
the prime field, in characteristic two as well. Only the faithful image
D is used here; the nonfaithful kernel term of §2 remains paid by the
cross pairing.

For t=c\_p d j/2 the contribution to C\_in is at most

\[
c_p\big(dj+(k-1)dj+ej(j+1)/2\big)\le (2k+1/2)t+t^2/3,
\]

since e/d≤1/2 and 2e/(c\_p d²)≤1/3. In the solvable case the linear
coefficient is 5/2.

\textbf{Abelian image.} Fix p and put K=O\^{}p(G). On each inner
elementary abelian p-chief layer we have a direct sum of simple
K-modules; retain the ones with abelian K-image. Each such simple U has
nontrivial R-action. Group the retained summands across layers according
to the subgroup L = ker(R → GL(U)), with total dimension d\_L in that
block. Put D = Σ d\_L.

Every nonidentity element of the K-image on U has no nonzero fixed
vector: its fixed space is K-invariant since the image is abelian, and
it is not all of U. The image therefore acts freely on nonzero vectors
and has order prime to p, so h vanishes by averaging. In particular
\textbar R/L\textbar{} divides p\^{}dim(U)−1. Two simples in different
blocks cannot pair under an invariant bilinear form. Choose r in one
kernel but not the other. The difference r−1 is onto on one summand and
zero on the other. Invariance gives zero pairing. This argument requires
neither semisimplicity of R itself nor any classification of its
characters.

Write a(L) for the dimension of K-invariant alternating forms on the
block. On adjoining a simple U of dimension e to a partial sum W, with
new dimension m, the increase in alternating dimension is at most m−1.
Indeed a form vanishing on W×W is determined by its row at any fixed
nonzero u∈U. The K-translates of u span U, their rows follow by
invariance, and skew symmetry determines the opposite entries. That row
vanishes at u. Rank-nullity for restriction proves the bound, without an
assumption that restriction is onto. If e≥2 at each step, then m−1 ≤
(m²−(m−e)²)/4, so a(L) ≤ d\_L²/4.

\textbf{Odd characteristic.} Fix p≥3 and let W be the sum of the
retained abelian-image simples, with t=log \textbar W\textbar/2. Write j
for the largest multiplicity of any irreducible K-isomorphism type in
this sum (if W=0 the assertion is immediate). We claim that log of the
number of invariant alternating forms is at most jt. A cross term
between two simple summands is zero unless their types are dual, and
otherwise its dimension is at most the dimension of either summand by
Schur's lemma and evaluation at a nonzero vector. On an individual
simple U the logarithmic cost of alternating forms is at most (log
\textbar U\textbar)/2. Indeed, if there is a nonzero invariant
alternating form, it is nondegenerate and identifies all other forms
with self-adjoint elements of the finite division ring End\_K(U), a
field. The adjoint sends each action operator to its inverse. Unless
every action element is its own inverse, it is a nontrivial involution
of this field, so the fixed field has order the square root of the field
order, which is at most the square root of \textbar U\textbar. In the
exceptional case the commuting action operators are signs, and
irreducibility makes U one-dimensional, with no nonzero alternating
form. Counting each nonzero cross term twice and each diagonal term with
its half bound therefore gives the claimed jt.

Choose an isomorphism type of multiplicity j. The ambient G-action on
the chosen restricted chief factors permutes K-types and preserves their
multiplicities, by transport of summands under conjugation. K acts
trivially on types so an orbit that moves has at least p types, each
occurring j times. Thus log \textbar W\textbar≥pj log p≥4j. If the
chosen type is fixed, its R-kernel L is G-invariant and proper. The
nontrivial action of the p-group G/K on R/L (because {[}R,G{]}=R, with
{[}K,R{]}≤L) excludes a one-dimensional simple: its faithful R/L image
would have size at most p−1. For p=3 a two-dimensional simple is also
excluded. Its R/L would have order dividing eight, and any nontrivial
involution in it acts as −I by irreducibility and the fixed-point-free
property. It would be cyclic, with automorphism group of 2-power order.
Thus a fixed type has \textbar U\textbar≥16, so again log
\textbar W\textbar≥4j. Consequently j≤t/2, and the total cost (including
the carrier and trivial first cohomology) is at most 2t+t²/2.

\textbf{Characteristic two.} At p=2 every e≥2. For D\textgreater0 write
M=D/2 and set b to half the largest d\_L. These need not be assumed
integral. Then Σ a(L) ≤ Σ d\_L²/4 ≤ bM and the total binary charge is at
most (2+b)M, with no other cost from these summands. For D=0 use M=b=0,
with no requirement for a special witness.

Writing u for the total nonabelian-image weight and v for the
odd-characteristic abelian-image weight, we have proved

\[
C_{\rm in}\le \alpha u+u^2/3+2v+v^2/2+(2+b)M,\tag{3}
\]

where α=2k+1/2. In particular u+v+M counts half the sum of log orders of
all inner factors. This estimate uses only the original prime fields for
the abelian-image factors.

\section{Two estimates for the same
maximum}\label{two-estimates-for-the-same-maximum}

Define

\[
L=\max_{x\in Q}\left(\log|x^Q|+\sum_pc_pd_{U_p}(x)\right).
\]

Put σ(T)=log(\textbar T\textbar/κ(T)) and s=Σ\_T r\_T σ(T). The two
estimates are

\[
X\ge L+s+u+v+M,\qquad X\ge2b+1\quad\text{if }M>0.\tag{4}
\]

In addition, when M\textgreater0 either 2b≤M or X≥M+2. For the first
choose x attaining L and a uniform lift g in xR. The centralizer image
in Q lies in C\_Q(x). Thus

\[
|g^G|=[G:RC_G(g)]\cdot[R:C_R(g)]\ge |x^Q|\cdot[R:C_R(g)].
\]

Intersect C\_R(g) with the one series chosen in §3. Each successive
section embeds into the corresponding fixed subgroup under g. The log
index is therefore at least the sum of the log indices of these fixed
subgroups. The outer contribution is constant on the coset. On an inner
factor we prove the needed half-dimension case of
\href{https://www.renyi.hu/~maroti/avgdimrevextra.pdf\#page=2}{Guralnick--Maróti,
Theorem 1.1}.

Let a finite group R act linearly on a finite-dimensional V over any
field, with no trivial R-composition factor. For every linear
endomorphism x (even singular, no normalizing hypothesis)

\[
\mathbb E_{r\in R}\dim\ker(x-r)\le\dim V/2.
\]

Indeed in V⊕V let Γ\_r be the graph of r. For every subspace W put F(W)
= E dim(W∩Γ\_r) − dim(W)/2. This is supermodular:
F(W)+F(U)≤F(W+U)+F(W∩U) since (W∩Γ\_r)+(U∩Γ\_r)⊆(W+U)∩Γ\_r. Values lie
in a finite set, so choose a maximizer of largest dimension. The
inequality forces it to contain every other maximizer. The R×R-action
preserves F by (a,b)Γ\_r=Γ\_\{bra⁻¹\}. Hence the chosen W is
R×R-invariant.

Write A for its first projection and A₀=\{v:(v,0)∈W\}. For (v,w)∈W one
has (av−v,0)∈W for all a∈R. Thus A/A₀ is a trivial R-section, so zero.
Consequently W=A⊕B for a subspace B of the other coordinate. For every r
the intersection with Γ\_r projects injectively onto subspaces of both A
and B, hence has dimension at most min(dim A,dim B)≤dim(W)/2. The
maximum of F is therefore zero since F(0)=0. Test W=Γ\_x to finish.

Apply this to the given inner G-chief module V, on which R has no
trivial composition factor by §3. For g₀ a fixed lift of x, dim
Fix(g₀r)=dim ker(g₀⁻¹−r). Hence the expected sum of the inner log
indices is at least u+v+M.

For a nonabelian chief factor A/B=T\^{}a inside R partition xR into
cosets of A. Conjugation by a uniform element of each such coset acts on
A/B as a uniform inner translate of a fixed automorphism. An element of
A/B can be fixed only if its conjugacy class is stabilized by that
automorphism, and then its probability of being fixed is the reciprocal
of its class size. Summing shows that the mean order of the fixed
subgroup is exactly the number of stabilized classes, at most κ(T)\^{}a,
even if the components are permuted. By concavity of log the mean log
index is therefore at least a σ(T). Adding all the contributions proves
the first estimate. There is no independence assumption.

For the second estimate suppose M\textgreater0. Let N be the preimage in
R of the elements of R/R′ fixed by all G. It is a G-normal subgroup. A
retained binary constituent gives a nontrivial abelian image of R, so
R/R′≠1. Since {[}R,G{]}=R, N≠R. If \textbar R:N\textbar=2 the action on
R/N would be trivial, again impossible. Therefore N and each binary
block kernel have index at least three, the latter by oddness. Choose g
in R outside N, the largest block's kernel, and one other block kernel
if present. These at most three proper subgroups cannot cover R: each
has size at most \textbar R\textbar/3 and they all contain the identity.

Then g moves every dimension of the chosen blocks on the actual chief
layers. The same centralizer comparison multiplies the corresponding
indices inside R. Because g is outside N, some G-conjugate has a
different image in R/R′. Thus its G-class includes at least two
R-classes, each of the same size by normality. Consequently X≥2b+1.
Moreover, if 2b\textgreater M and there are two or more blocks,
X≥2b+2+1\textgreater M+2. If there is a single block, X≥2M+1≥M+2 because
M≥1. Thus \textbf{either 2b≤M or X≥M+2}. The element g lies over the
identity of Q, and is not credited with any additional contribution from
L.

\section{Nonabelian simple factors and a small outer
budget}\label{nonabelian-simple-factors-and-a-small-outer-budget}

We will show that C\_s≤f(s), with s=0 if G is solvable and s≥7/2
otherwise.

\textbf{Join the prime contributions.} Fix an isomorphism type T and an
occurrence label i. Match the corresponding perfect covers P\_\{p,T,i\}
by isomorphisms of their simple quotients to T, retaining repeated
labels. Form the subgroup J of their direct product consisting of tuples
having the same image in T. It maps onto T and each cover, and the
kernel of J→T is central. Since T is perfect, J=J′Z(J); taking
commutators gives J′=(J′)′. Each projection of J′ onto its assigned
perfect cover is surjective. Therefore each assigned prime part divides
\textbar J′\textbar, and their product divides \textbar J′\textbar{}
since their primes are distinct. The simple quotient of J′ is T with
central kernel, so J′ is itself a perfect cover D\_\{T,i\}. We obtain
C\_s≤Σ\_T Σ\_i log \textbar D\_\{T,i\}\textbar. This inequality
suffices, and unlike taking the centre's prime parts first it does not
require equality. Only the simple quotient, not the occurrence as a
section in G, has been identified across columns.

\textbf{Bound for one cover.} Let P be a finite perfect group with
nonabelian simple quotient T=P/Z(P), and write C=Z(P),
n=\textbar T\textbar, y=log n, z=log\textbar C\textbar. Burnside's
two-prime theorem gives at least three distinct prime divisors of n.~If
n is even it is divisible by four: otherwise an involution is odd in the
regular action, contrary to perfectness. Hence n=60 or n≥84 (an odd such
n is at least 105). By A2, σ≥59y/100, so σ\textgreater7/2 for n≥84. For
n=60, κ(T)≤60\^{}(41/100)\textless6, hence σ≥log 12\textgreater7/2.

The square of the exponent e of C divides n, a classical Schur
multiplier divisibility theorem
(\href{https://doi.org/10.1515/crll.1904.127.20}{Schur, 1904, Theorem
8}; see also
\href{https://www.impan.pl/shop/en/publication/transaction/download/product/82004\#page=5}{Schmid's
central-extension sequence, p.~115}). For completeness, choose a complex
linear character λ of C of order e, possible by the structure theorem
for finite abelian groups. In every irreducible representation of P over
λ, the centre acts by λ times the identity and the determinant is
trivial by perfectness. Its degree d therefore satisfies e \textbar{}
d.~In the complex regular representation, the λ-isotypic space for C has
dimension n (restrict to C), but also dimension Σ d² over exactly those
irreducibles (decompose over P). This proves the divisibility. By A4r,
\textbar C\textbar{} divides e².

Write a=v\_p(n), b=v\_p(\textbar C\textbar). Thus b≤2⌊a/2⌋. When a=2 we
can strengthen this to b≤1. Let D be Sylow p in P, so C\_p≤D and
\textbar D/C\_p\textbar=p². Transfer P→D/D′ sends each element of C\_p
to its {[}P:D{]} power modulo D′, and is trivial by perfectness. Indeed
for right coset representatives t write tg=d(t,g)t′, with d(t,g)∈D. The
product of the d(t,g) modulo D′ is multiplicative because t↦t′ is a
permutation, and each factor equals g if g∈C\_p.~Coprimality now gives
C\_p≤D′. The quotient D/C\_p is abelian of order p². If cyclic, D is
abelian; otherwise D′ is generated by a single central commutator of two
lifts, of order at most p since their pth powers are central. This
proves b≤1.

Consequently for every p dividing n,

\[
b\le(4/3)(a-1).
\]

This follows for a=1,2,3 from b≤0,1,2 respectively, and for a≥4 from
b≤a. Summing with weights log p and using the three distinct primes
gives

\[
z\le(4/3)(y-\log30)<(4/3)y-13/2,\quad\text{since }30^8>2^{39}.
\]

Write σ=σ(T), c(P)=y+z. We have c(P)≤7y/3−13/2 and σ≥59y/100. Thus

\[
f(\sigma)-c(P)\ge(3481/20000)y^2-(1223/600)y+13/2>3/8,
\]

by completing the square. For a type with k\_T=k maximal among the
simple factors we need a little more: for every u≥0,

\[
c(P)+(2k-\sigma)u-u^2/6\le f(\sigma).\tag{S}
\]

For k=2 this follows since σ≥7/2 and u/2−u²/6≤3/8. For k≥3 put a=59/100,
x=k−3≥0, Y=42/5+(5/2)x. By §4, y≥Y. The polynomial f(ay)−7y/3+13/2
increases for y≥Y. Hence

\[
f(\sigma)-c(P)\ge f(aY)-7Y/3+13/2\ge(3/2)(2k-aY)^2.
\]

For the last inequality, subtract the right side: the result is
376/15625 + (17099/30000)x + (1079/1600)x². First bound (2k−σ)u ≤
(2k−aY)u using u≥0. Completing the square in u now gives (S).

The other covers each cost at most f of their own weight. By
f(x+y)=f(x)+f(y)+xy and summing over all covers, C\_s≤f(s), and if
s\textgreater0 then s≥7/2 and

\[
C_s+(2k-s)u-u^2/6\le f(s).\tag{S'}
\]

Indeed replacing σ with the larger s decreases the extra term. The sum
is empty precisely for solvable G.

\textbf{Outer factors.} If R has a nontrivial abelian quotient then an
outer factor exists. In fact R/R′ has a simple nonzero quotient for the
G-action, and {[}R,G{]}=R excludes a trivial action there. R acts
trivially on that quotient. In particular this applies if G is solvable
and R≠1, or if M\textgreater0 by the nontrivial abelian image of R on a
retained binary summand.

Any outer factor gives L≥log 3. In odd characteristic some element moves
at least one dimension. In characteristic two a nontrivial action
element has odd order in the image since the normal Sylow 2-subgroup of
Q acts trivially. It must move at least two binary dimensions by
semisimplicity and GL₁(2)=1. More generally, the normal Sylow p-subgroup
of Q acts trivially on every irreducible F\_p-module since it has a
fixed vector and its fixed space is Q-invariant.

If an outer factor occurs and L\textless2, there is only one, as two
kernels of nontrivial actions cannot cover Q. It is over F₃. Also Q must
be abelian, since otherwise one can avoid both the centre and the
kernel, contributing at least 1+log 3. On a simple module for an abelian
group every nonidentity image element has zero fixed space by
invariance. Hence the dimension is one. Put O=log
\textbar Q′\textbar+C\_out. The outer cost is the logarithm of a
positive integer N (the product of the derived quotient order, outer
carrier orders and form-space cardinalities). Its one outer layer has
order three, so 3 divides N. By (6), log N≤f(log 3)\textless log 6;
hence N=3. We conclude

\[
L=\log3,\qquad O=L,\qquad f(L)-L>3/8.\tag{5}
\]

This strict reserve is needed only when combining the remaining costs.

\section{The nilpotent quotient with simultaneous
weights}\label{the-nilpotent-quotient-with-simultaneous-weights}

The remaining required estimate is

\[
\log|Q'|+C_{\rm out}\le f(L).\tag{6}
\]

We reduce it to an inequality for one acting prime. Let P be an
\(\ell\)-group and for each prime p≠\(\ell\) let V\_p be a
finite-dimensional F\_p P-module with no nonzero fixed vector, with only
finitely many nonzero. Put

\[
W=\sum_p c_p\dim V_p,\qquad h(x)=\sum_p c_p d_{V_p}(x),
\]

\[
J=\sum_p c_p\big(\dim V_p+A_P(V_p)\big),\qquad T=\max_{x\in P}(\log|x^P|+h(x)).
\]

The claim for this new notation is

\[
\log|P'|+J\le f(T).\tag{7}
\]

Assuming (7), we prove (6) by induction on the number of prime divisors
of \textbar Q\textbar. The following shorter reduction also works with a
finite indexed family of modules, allowing repeated primes. Write Q=P×H
with P a Sylow \(\ell\)-subgroup and \textbar P\textbar{} coprime to
\textbar H\textbar. For each U\_p with p≠\(\ell\) put
F\_p=Fix\_\{U\_p\}(P) and let C\_p be the kernel of the sum of the
operators g∈P. Averaging (\textbar P\textbar{} is invertible in the
field of p elements) gives a Q-invariant decomposition U\_p=C\_p⊕F\_p,
with no nonzero P-fixed vectors in C\_p.~For p=\(\ell\) put C\_p=0 and
F\_p=U\_p, since P acts trivially by the hypotheses of §6. All F\_p have
no nonzero H-fixed vectors.

Every invariant alternating form has zero cross-pairing between C\_p and
F\_p when p≠\(\ell\): for c∈C\_p and v∈F\_p, invariance gives
\textbar P\textbar B(c,v)=B(Σ\_\{g∈P\}gc,v)=0. Alternation also makes
B(v,c)=0 in all characteristics. Because the p-Sylow acts trivially,
invariance under the prime-to-p subgroup is equivalent to full
Q-invariance. It follows that C\_out is at most the sum of the two
weighted costs defined using P-invariant forms on the C\_p and
H-invariant forms on the F\_p.~The latter family retains the same
trivial p-Sylow-action condition.

Let T\_P and T\_H be the respective maxima of log class size plus
weighted displacement for these two families. Choose maximizers x∈P,
y∈H. By coprimality, (x,1) and (1,y) are powers of (x,y), so every
vector fixed by their product is fixed by each component. On C\_p its
displacement is at least that of x; on F\_p it is exactly that of y.
Classes multiply in the direct product. Consequently L≥T\_P+T\_H. The
derived subgroup is also the product of the two derived subgroups.
Applying (7) to P and the induction hypothesis to H gives a bound
f(T\_P)+f(T\_H)≤f(T\_P+T\_H)≤f(L), since the two maxima are nonnegative.
This proves (6), with the trivial group as the immediate base case.

\section{High breadth in a finite prime-power
group}\label{high-breadth-in-a-finite-prime-power-group}

For x in P put β\_P(x)=log\_\(\ell\) \textbar x\^{}P\textbar. If
log\_\(\ell\) \textbar P′\textbar\textgreater b(b−1)/2 for an integer
b≥1, the elements of breadth at least b generate P. Moreover they cannot
be covered by two proper subgroups, one of index at least four, when
\(\ell\)=2. These are
\href{https://arxiv.org/pdf/1804.01745\#page=1}{Skutin's Theorems 1.1
and 1.3}. We give the argument via his Theorem 2.1 to specify the exact
range needed.

A union of three proper subgroups cannot be all of a finite
\(\ell\)-group if \(\ell\)\textgreater2 or if one of the indices is at
least \(\ell\)². For \(\ell\) odd this follows by summing sizes with
overlap. At \(\ell\)=2 the union of the first two has proportion at most
3/4 since the intersection has proportion at least the product of the
proportions. A third of index at least four still shares the identity.
Also a union of two proper subgroups never covers a group.

Suppose the elements of breadth at least n≥1 lie in two proper subgroups
and those of breadth at most k≥n−1 generate P, with n,k integers. We
prove by induction on the order that

\[
\log_\ell|P'|\le(n-1)(n-2)/2+k.\tag{8}
\]

For abelian P this holds. For n=1, a nonabelian P would be covered by
the two groups and its centre, whose index is at least \(\ell\)²,
impossible. Otherwise enlarge the two subgroups to maximals. If the
enlarged subgroups coincide, keep that one and add a different maximal,
since P is noncyclic. Call the resulting pair H₁,H₂. Modulo their
intersection the group is an elementary abelian plane. Choose a third
maximal C through that intersection, and put D=C∩H₁=C∩H₂. Put Y=\{c∈C :
{[}c,P{]}≤C′\}. This subgroup projects into the centre of P/C′.

For c in C, β\_C(c)≤β\_P(c). Equality implies that its C-class is its
P-class, hence c belongs to Y. All members of C outside D have breadth
in P at most n−1 and generate C. If Y=C then P/C′ is abelian since it is
central-by-cyclic. Apply (8) inductively to C with the same n,k, using D
twice, to finish. If Y\textless C then D and Y cover the elements of
C-breadth at least n−1.

If {[}C:Y{]}=\(\ell\) the group P/C′ has centre of index at most
\(\ell\)², so \textbar P′/C′\textbar≤\(\ell\). Indeed a noncyclic
central quotient of that order is an elementary abelian plane, and the
derived group is generated by the commutator of two lifts, central of
order dividing \(\ell\). For k≥2 apply (8) on C with parameters n−1,n−1.
Adding one to its bound gives (n−1)(n−2)/2+2, as needed. For k=1 we have
n=2 and C outside D∪Y is central in C. The three-subgroup argument
implies that C is abelian. Then \textbar P′\textbar≤\(\ell\) suffices.

Finally if {[}C:Y{]}≥\(\ell\)², C outside D∪Y generates C by the
three-subgroup argument, and has C-breadth at most n−2. Induction with
parameters n−1,n−2 gives log\_\(\ell\) \textbar C′\textbar≤(n−1)(n−2)/2.
Choose x outside C of breadth at most k by generation. Modulo C′ the
commutators of x with C form a subgroup of order at most
\textbar x\^{}P\textbar, and this subgroup is P′/C′. Indeed C/C′ is
abelian, x acts on it, and the image of x−1 on it is normal and gives an
abelian quotient. This proves (8).

If all elements of breadth at least b lie in one proper subgroup, its
complement generates P, so (8) with n=b and k=b−1 is a contradiction.
For two covering subgroups at \(\ell\)=2 with one index at least four,
their joint complement also generates by the three-subgroup argument.
The same parameters again give a contradiction.

\section{Comparing one representation type with the whole
weight}\label{comparing-one-representation-type-with-the-whole-weight}

Use the notation of (7). Write c=log \(\ell\) and choose b least
nonnegative with log\_\(\ell\) \textbar P′\textbar≤b(b+1)/2. Put D=bc
and Δ=T−D. Call elements of breadth at least b high. They generate P by
§8 if b\textgreater0, and otherwise all elements are high. Each has
h(x)≤Δ, so Δ≥0, and

\[
\log|P'|\le D/2+D^2/(2c)\le f(D).\tag{9}
\]

If W=0 this is sufficient. Otherwise split every V\_p over an algebraic
closure of F\_p.~There is no change of characteristic. Group the
absolutely irreducible types together with their duals, within each
p.~For such a group write d for the common degree, m for the total
multiplicity and a=log p.~Its weight is w=amd and its cost in J is wK.
With distinct dual types of multiplicities i and j, one possibly zero,
K=1+ij/(md)≤1+m/(4d). For a self-dual type in odd characteristic there
is a unique invariant form up to scalar. It is either symmetric or
alternating. Accordingly

\[
K=1+(m-1)/(2d)\qquad\text{or}\qquad K=1+(m+1)/(2d).
\]

These formulas follow by Schur's lemma. In the self-dual case the
multiplicity-space form must respectively be alternating or symmetric.
For a pair the arbitrary cross block determines the whole alternating
form, even in characteristic two. If \(\ell\) is odd no nontrivial
absolute type is self-dual, because the centre of its nontrivial image
contains a scalar of order \(\ell\), incompatible with an invariant
nondegenerate form. Thus no other case is needed.

The ratios K average to J/W with weights w/W. It suffices to show for
\textbf{each} group of types

\[
KW\le f(T)-\log|P'|.\tag{10}
\]

In particular a sufficient test is K W≤z(T−z/2+1/2) for any 0≤z≤Δ, since
the right hand side equals f(T)−f(T−z).

Here are the lower bounds on Δ. If the selected types move every
dimension outside the common kernel, then Δ≥amd by generation. This
applies to linear characters and to an alternating type of degree two,
whose matrices have determinant one and are semisimple. Otherwise when
d\textgreater1 we have Δ≥amd(1−1/\(\ell\)) and \(\ell\) divides d.~For a
proof take the faithful image of the absolute type. It is a nonabelian
\(\ell\)-group. Choose a nonidentity central element modulo its centre,
and generate an abelian normal subgroup from a lift and the centre. This
subgroup is not central, so its simultaneous weight spaces form a
nontrivial transitive system by irreducibility. A maximal subgroup
containing the stabilizer of one space has index \(\ell\) and is normal.
Grouping the weight spaces according to cosets of this subgroup gives
\(\ell\) blocks of equal dimension, cyclically permuted by each element
outside that subgroup. The fixed vectors project injectively to any one
block. The same displacement holds on the dual. Use a high element
outside the preimage of the subgroup.

The mean of h over P is at least (1−1/\(\ell\))W. On each absolute type
multiply a uniform element by all powers of a lift of a central scalar
of order \(\ell\) in its image. Each eigenvalue gets at most one
opportunity to be 1. Averaging over powers preserves uniformity. Since
the centre of a nonabelian P has index at least \(\ell\)² we obtain

\[
W\le\frac{\ell T}{\ell-1},\qquad\text{and for nonabelian }P,\qquad W\le\frac{\ell(T-c(1-\ell^{-2}))}{\ell-1}.\tag{11}
\]

If types of total weight z move fully outside a common proper kernel H,
then Δ≥z and

\[
W\le\frac{\ell T-z}{\ell-1}.\tag{12}
\]

Indeed condition the average on the complement of H. For any other
absolute type, if H acts trivially this only increases mean
displacement. Otherwise its image meets the centre of the image of P
nontrivially by normality and the \(\ell\)-group class equation. The
scalar argument then works on the complement, using a lift in H. Hence
the conditional mean is at least z+(1−1/\(\ell\))(W−z).

\section{Odd acting prime}\label{odd-acting-prime}

Suppose \(\ell\)≥3. We prove (10). Each selected type is paired with a
different dual. When d\textgreater1, we have d≥3 and may take z=2am≤Δ.
By (11), W≤3T/2. We have 3K≤z+1, since K≤1+m/12 for m≥2 and K=1 for m=1.
Thus (3K/2)T≤z(T−z/2+1/2) by checking at T=z and comparing slopes, using
z≥2.

For d=1 first set z=am. By (12), W≤(3T−z)/2, since T≥z. It suffices that
2K≤z+1 and 3K/2≤z by the same endpoint and slope comparison. These hold
for m≥3 since K≤1+m/4 and a≥1. For m=2 and p≥3 use a\textgreater3/2. For
m=1 and p≥3 use also K=1.

If p=2 and m=1, the linear character has nontrivial odd order. Its
square is different and occurs by Frobenius invariance. As the selected
pair has total multiplicity one this other occurrence is outside it. The
two kernels coincide, so take z=2 for the displacement and (12). With
K=1 this suffices.

For p=2 and m=2 take z=2. Only K=3/2 remains since K=1 already works. If
P is abelian then D=0 and K(3T−2)/2≤f(T) for T≥2, the difference being
(T−2)(T−3/2)/2. If P is nonabelian, (11) gives W≤3(T−4/3)/2, since c≥3/2
and 1−\(\ell\)⁻²≥8/9. Thus K W≤9T/4−3. Keep the saving in (9), namely
f(D)−log \textbar P′\textbar≥D²/6. With T=D+Δ we have

\[
\begin{aligned}f(T)-f(D)+D^2/6-(9T/4-3)&=D^2/6+(\Delta-9/4)D+\Delta(\Delta+1)/2\\&\quad-9\Delta/4+3\\&\ge D^2/6-D/4+3/2>0,\end{aligned}
\]

where the middle expression is increasing in Δ≥2. This proves (10) for
all odd \(\ell\).

\section{Acting prime two}\label{acting-prime-two}

Now \(\ell\)=2, so a=log p\textgreater3/2. First take a linear type
group with m≥2 or an alternating degree-two type with any multiplicity.
Put z=amd. Both move fully outside the kernel, so Δ≥z and W≤2T−z by
(12). In the linear case 2K≤m+1≤z. In the alternating plane case
2K=(m+5)/2≤3m≤z. Thus K(2T−z)≤z(T−z/2+1/2) by the endpoint and slope
test. For abelian P the only remaining types have d=m=1 and K=1. Here
D=0, and 2T−a≤f(T) by completing the square.

For nonabelian P, (11) gives W≤2T−3/2. Suppose first Δ≥2. For K=1 take
z=2. If K\textgreater1 and d=2 in the remaining cases, then m≥2. Take
z=am≥3 using the displacement estimate of §9. A symmetric type has
2K=3/2+m/2≤3/2+z/3. A pair of distinct dual types has
2K≤2+m/4≤2+z/6≤3/2+z/3. For d≥4 take z=2am≥3, again at most Δ, giving
2K≤2+(m+1)/4≤9/4+z/12≤3/2+z/3. These exhaust the possibilities since
d\textgreater1 is even. For z≥3 the bound on 2K is at most z. At T=z the
required endpoint inequality follows from

\[
z(z+1)-(3/2+z/3)(2z-3/2)=(z-3)^2/3+(z-3)/2+3/4>0.
\]

This proves (10) by comparison of slopes.

Suppose finally that P is nonabelian, W\textgreater0 and Δ\textless2.
Then b≥1. Each high element moves at most one absolute dimension in
total and only in characteristic three, since log 5\textgreater2. As the
high elements generate, every occurring absolute type is nontrivial on
some high element. Hence all are in characteristic three, with
multiplicity one, and two different dual types cannot both be present
since their kernels are identical.

For any partition of the occurring types into two nonempty collections,
the high elements lie in the union of the kernels of the two
corresponding sums. Both subgroups are proper, so §8 forces both to have
index two. If there is more than one type, isolating each gives only
linear signs. There are at most two, since two distinct signs together
have kernel of index four, precluding a third by another partition. With
just one type the degree is at most two by §9, and an alternating plane
is excluded by its full displacement.

We have proved J≤2log 3, since there is no alternating contribution in
any of these cases. Also Δ≥log 3 and D≥1, so

\[
f(T)-f(D)=\Delta(D+(\Delta+1)/2)>2\log3.
\]

This proves (7) also in the last case. Hence (6) holds for every
nilpotent quotient with the stated weights.

\section{Combining the estimates}\label{combining-the-estimates}

Return to §§3--6, with b,M from the binary kernel blocks, and put
Z=L+s+u+v. First we show

\[
\log|Q'|+C_{\rm out}+C_s+\alpha u+u^2/3+2v+v^2/2\le f(Z).\tag{13}
\]

By (6), log \textbar Q′\textbar+C\_out≤f(L). If s\textgreater0, (S′) is
precisely C\_s+αu+u²/3≤f(s+u). Superadditivity absorbs f(L) and s≥7/2
pays the v terms via the increment from L+s+u. Suppose s=0. Then α=5/2.
If R=1 there is nothing more to pay. Otherwise solvability ensures
R/R′≠1. Thus L≥log 3 by §6. The v term is covered even starting at L
alone, and so is the u term when L≥2. For L\textless2 the maximum extra
amount required for u is bounded by

\[
(2-L)u-u^2/6\le3(2-L)^2/2<3/8.
\]

This is covered by (5), proving (13).

If M=0 we are done by (2)--(4) and (13). Otherwise an inner binary
summand gives R a nontrivial abelian quotient and Z≥L≥log
3\textgreater3/2. All that remains is

\[
f(Z)+(2+b)M\le f(X).
\]

By (4), X≥Z+M and X≥2b+1. If X≥M+2, then

\[
\begin{aligned}f(X)-f(Z)&\ge f(X)-f(X-M)=M(2X-M+1)/2\\&\ge M(X+3)/2\ge M(b+2).\end{aligned}
\]

If X\textless M+2, then 2b≤M by the dichotomy in §5. Thus

\[
f(X)-f(Z)\ge f(Z+M)-f(Z)=M(Z+(M+1)/2)\ge M(b+2).
\]

This proves log \textbar G′\textbar≤f(log B(G)) for finite G.

For a possibly infinite G with B(G)≤n, take any finite set of distinct
elements of G′. Each is a product of commutators and their inverses.
Collect their entries into a finitely generated subgroup H so the set
lies in H′. The centre of H is the intersection of the centralizers of a
finite generating set and has finite index. Hence H′ is finite by
Schur's theorem. The centre is finitely generated abelian by
finite-index generation, so it contains a torsion-free subgroup C of
finite index. Then H/C is finite, H′ embeds in (H/C)′ and
B(H/C)≤n.~Every such finite set therefore has size at most n\^{}((1+log
n)/2). This proves the same assertion for G′.

The power-of-two equality examples are classical. One model on F₂\^{}d ×
Λ²F₂\^{}d adds the bilinear map with entries x\_i y\_j for i\textless j
to the second coordinate in the product. The commutator is x∧y, giving
class maximum 2\^{}(d−1) and derived order 2\^{}binom(d,2) for d≥2.
These are checks of the claimed exponent. Nothing here determines the
exact maximum at every n or replaces log n by the number of prime
divisors counted with multiplicity.

\section{Formalisation and
reproducibility}\label{formalisation-and-reproducibility}

The accompanying Lean 4.37.1 source archive uses Mathlib 4.37.1 at
commit 58f6e1abecd1 (full hash in the source archive).

The theorem wiegold\_bound\_of\_two in namespace HaulJoin (W21Join.lean)
has two explicit propositional inputs: SimpleClassNumber, the bound
\(\kappa(T)^{100}\le |T|^{41}\) for every nonabelian finite simple T;
and SimpleCoverKernel, two-generation of the central kernel of any
finite perfect cover of a nonabelian simple group. These are the two
published theorems stated in Section 1. No formal proof of either input
is claimed here. Earlier formal work on Skutin's breadth theorem is
credited in the
\href{https://github.com/google-deepmind/formal-papers-2018/blob/main/arxiv/1804.01745/README.md}{Google
DeepMind formal-papers repository}. The separate Burnside development
proves the two-prime solvability theorem, and the final Lean statement
covers arbitrary groups, not merely groups of finite order. The source
archive gives the precise versions and replay instructions.

\section{Declarations}\label{declarations}

\textbf{Funding.} No funding was received for this work.

\textbf{Competing interests.} The author declares no competing
interests.

\textbf{AI use.} The author used OpenAI's Astra 6.3 and Anthropic's
Claude Fable 5.2 to carry out their research strategy and assist with
proof development, Lean formalisation and manuscript preparation. The
author takes full responsibility for the content.

\section{References}\label{references}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  B. H. Neumann, Groups covered by permutable subsets, \emph{J. London
  Math. Soc.} 29 (1954), 236--248.
\item
  J. Wiegold, Groups with boundedly finite classes of conjugate
  elements, \emph{Proc. Roy. Soc. A} 238 (1957), 389--401.
  \href{https://doi.org/10.1098/rspa.1957.0007}{DOI}.
\item
  J. Wiegold, Commutator subgroups of finite p-groups, \emph{J. Austral.
  Math. Soc.} 10 (1969), 480--484.
  \href{https://doi.org/10.1017/S1446788700007758}{DOI}.
\item
  I. M. Bride, Second nilpotent BFC groups, \emph{J. Austral. Math.
  Soc.} 11 (1970), 9--18.
  \href{https://doi.org/10.1017/S1446788700005905}{DOI}.
\item
  P. M. Neumann, An improved bound for BFC p-groups, \emph{J. Austral.
  Math. Soc.} 11 (1970), 19--27.
  \href{https://doi.org/10.1017/S1446788700005917}{DOI}.
\item
  M. R. Vaughan-Lee, Breadth and commutator subgroups of p-groups,
  \emph{J. Algebra} 32 (1974), 278--285.
  \href{https://doi.org/10.1016/0021-8693(74)90138-0}{DOI}.
\item
  R. M. Guralnick and A. Maróti, Average dimension of fixed point spaces
  with applications, \emph{Adv. Math.} 226 (2011), 298--308.
  \href{https://doi.org/10.1016/j.aim.2010.06.023}{DOI};
  \href{https://www.renyi.hu/~maroti/avgdimrevextra.pdf}{revised author
  PDF}.
\item
  A. Skutin, Proof of a conjecture of Wiegold, \emph{J. Algebra} 526
  (2019), 1--5.
  \href{https://arxiv.org/abs/1804.01745}{arXiv:1804.01745}.
\item
  I. Gorshkov, On the order of a finite group with trivial centre and
  bounded conjugacy classes,
  \href{https://arxiv.org/abs/2609.31387}{arXiv:2609.31387}, 2026.
\item
  N. Nikolov and D. Segal, On finitely generated profinite groups, I:
  strong completeness and uniform bounds, \emph{Ann. of Math.} 165
  (2007), 171--238, p.~180.
  \href{https://annals.math.princeton.edu/wp-content/uploads/annals-v165-n1-p05.pdf}{Article
  PDF}.
\item
  G. Robinson, Answer to ``CFSG-free bound for the number of generators
  of a finite simple group,'' MathOverflow, 22 March 2021.
  \href{https://mathoverflow.net/questions/387146/cfsg-free-bound-for-the-number-of-generators-of-a-finite-simple-group}{Discussion}.
\item
  J. Fulman and R. Guralnick, Bounds on the number and sizes of
  conjugacy classes in finite Chevalley groups with applications to
  derangements, \emph{Trans. Amer. Math. Soc.} 364 (2012), 3023--3070.
  \href{https://dornsife.usc.edu/jason-fulman/wp-content/uploads/sites/224/2023/06/bounded.pdf}{Article
  PDF}.
\item
  J. Schur, Über die Darstellung der endlichen Gruppen durch gebrochen
  lineare Substitutionen, \emph{J. Reine Angew. Math.} 127 (1904),
  20--50. \href{https://doi.org/10.1515/crll.1904.127.20}{DOI}.
\item
  P. Schmid, On 2-extensions of the rationals with restricted
  ramification, \emph{Acta Arith.} 163 (2014), 111--126.
  \href{https://doi.org/10.4064/aa163-2-2}{DOI}.
\item
  W. Burnside, On groups of order \(p^a q^b\), \emph{Proc. London Math.
  Soc.} (2) 1 (1904), 388--392.
  \href{https://doi.org/10.1112/plms/s2-1.1.388}{DOI}.
\end{enumerate}

\end{document}